\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Sharp edge stability on the discrete cube and Ellis's Conjecture 11},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={edge isoperimetry, discrete cube, stability, subcubes, Ellis conjecture, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rev}{4dae46b2d95d8808e1bd28dad5875a4a81df3027c6b1a202bc14c7fad6ac5402}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL COMBINATORICS \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Sharp edge stability on the discrete cube\\[3pt]and Ellis's Conjecture 11}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 29 December 2026\par\medskip
\hrule\smallskip
\begin{abstract}
For a nonempty subset of the discrete cube let its excess be the difference
between its edge boundary and the logarithmic isoperimetric lower bound.
We prove that the excess is at least $3\log_2 3-4$ times the symmetric
difference from a nearest subcube, with best possible coefficient.
If the set has size $m$ a power of two and excess below $m/2$, we find
a subcube of the same size at distance at most the excess. This gives
the formula $f(2^{-j})=j2^{-j}$ in Ellis's Conjecture~11 for every
positive integer $j$. The minimum is attained in dimension $j+2$.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated research preprint.
No independent human peer review. Section~\ref{sec:lean} gives the
Lean statements and the scope of the computational checks.}

\section{Distance to a subcube}
Write $Q_n=\{0,1\}^n$ and join vertices that differ in one coordinate.
For $\varnothing\ne A\subseteq Q_n$ write $m=|A|$, let $e(A)$ count
unordered internal edges, and let $\partial A$ consist of edges with
exactly one endpoint in $A$. All logarithms are to base two.
Counting incidences gives the excess
\[
 E(A)=|\partial A|-m\log(2^n/m)=m\log m-2e(A).
\]
A subcube is obtained by fixing any number of bits to specified values.
This includes the full cube and individual vertices. Put
$D(A,B)=|A\triangle B|$ and $D_*(A)=\min_C D(A,C)$, minimizing over
all subcubes of $Q_n$. Ellis~\cite{ellis} asks for the function
\[
 f(\delta)=\inf\left\{\frac{E(A)}{m}\ \middle|\
 \begin{array}{l}
 n,d\ge0,\quad A\subseteq Q_n,\quad m=|A|=2^d,\\
 D(A,C)\ge\delta m\text{ for every subcube } C\subseteq Q_n
 \end{array}\right\}.
\]
At $\delta=1$ the admissible class is empty since a singleton in $A$
has distance $m-1$. Allowing $n=0$ makes no difference for $\delta>0$.

\begin{theorem}[Ellis's dyadic formula]\label{thm:main}
For every integer $j\ge1$, the minimum in the definition of $f(2^{-j})$
exists and equals $j/2^j$. It is attained for $n=j+2$, $d=j+1$.
The lower bound still holds if the distance condition is required only
for subcubes of cardinality $m$.
\end{theorem}

Ellis proved the formula for sufficiently large $j$, gave the upper
construction in Remark~4 and asked for the unrestricted formula in
Conjecture~11 of the arXiv version of~\cite{ellis}. His same-size argument
leads to a bound of the form $x\log(1/x)$, where $x$ denotes relative
distance. The obstacle at small $j$ is locating a suitable cube before
this bound can be applied.

\begin{theorem}[Unrestricted cardinality]\label{thm:linear}
Every nonempty $A\subseteq Q_n$ satisfies
\[
 E(A)\ge\gamma D_*(A),\qquad \gamma=3\log 3-4 .
\]
No larger constant works for all $A$.
\end{theorem}

\begin{theorem}[Prescribed cardinality]\label{thm:equal}
Let $m=2^d$. If $E(A)<m/2$, some $d$-dimensional subcube $C$ satisfies
$D(A,C)\le E(A)$.
\end{theorem}

The approximation in Theorem~\ref{thm:linear} permits a change of size.
For comparison, Ellis, Keller and Lifshitz~\cite[Theorem 1.5]{ekl}
approximate by a cube automorphism of an initial lexicographic segment
of the prescribed size, measuring excess above the exact minimum
boundary at that size. For powers of two the two notions of excess agree.
In our argument the change of size can be controlled quite precisely.
If $E(A)<m/2$ and $m=2^d$, Theorem~\ref{thm:linear} leaves just two
possible sizes for the approximating cube. The main step is to show that
a cube of size $m/2$ can be enlarged along a single coordinate. We then
use the exact binary edge profile to pass to all dyadic distances.

\section{A sharp linear estimate by splitting}
\begin{proof}[Proof of Theorem~\ref{thm:linear}]
We use $3/4<\gamma<1$, which follows from $3^{12}>2^{19}$ and
$3^3<2^5$. Proceed by induction on $n$, the assertion for $n=0$ being
immediate. Split in one coordinate and identify the two faces with
$Q_{n-1}$. Call their sections $P,Q$, with $a=|P|\ge b=|Q|$.
If $b=0$ we may use a subcube in the first face, since the excess is
unchanged. Otherwise let $k=|P\cap Q|$.

A best subcube for $P$ used only in its own face costs $D_*(P)+b$.
We can also use it in both faces at cost at most $2D_*(P)+D(P,Q)$
by the triangle inequality. Interchanging $P,Q$ gives two further
choices. Averaging the bounds for the duplicated cubes and comparing
with the single-face choices yields
\begin{equation}\label{eq:dist}
 D_*(A)\le D_*(P)+D_*(Q)+\min\{b,a+b-2k\}.
\end{equation}
With $p=b/m$ and binary entropy $h(p)=-p\log p-(1-p)\log(1-p)$,
extended continuously to the endpoints,
\[
 E(A)-E(P)-E(Q)=m h(p)-2k .
\]
On $[0,1/2]$ we have
$h(p)-2p\ge\gamma\min\{p,1-2p\}$.
Indeed equality holds at $0,1/3,1/2$, and the right side is affine
between consecutive points while the left side is concave. Hence
\[
 m h(p)-2k
 \ge\gamma\min\{b,a-b\}+2(b-k)
 \ge\gamma\min\{b,a+b-2k\}.
\]
Using the induction hypothesis on each face and~\eqref{eq:dist}
proves the inequality. For sharpness remove one vertex from $Q_2$.
The three remaining vertices span two edges, have excess $\gamma$,
and are at distance one from the full square. A distance of zero
is impossible by cardinality.
\end{proof}

\section{The binary edge profile}
For $k\ge0$ let $F(k)$ count the ones in the binary expansions of
$0,\ldots,k-1$. We record the required part of the edge-isoperimetric
theorem~\cite{harper,lindsey,bernstein,hart}, including a proof to make
the estimates at small dimensions explicit.

\begin{lemma}\label{lem:binary}
Any set of $k$ vertices of a cube spans at most $F(k)$ edges.
The first $k$ binary integers attain the bound.
\end{lemma}
\begin{proof}
Splitting into even and odd integers gives
\[
 F(2a)=2F(a)+a,\qquad F(2a+1)=F(a)+F(a+1)+a .
\]
Inducting on $a+b$ yields
$F(a+b)\ge F(a)+F(b)+\min(a,b)$.
A zero argument is immediate. For $a=2x,b=2y$ double the inequality
at $(x,y)$. For $a=2x,b=2y+1$ add the inequalities at $(x,y)$ and
$(x,y+1)$. For $a=2x+1,b=2y+1$ use $(x+1,y)$ and $(x,y+1)$.
In the last case the recurrences supply one extra unit, and the
sum of the two minima is at least $2\min(x,y)$.
Now induct on dimension, splitting the vertex set into faces of
sizes $a,b$. There are at most $\min(a,b)$ links across the split.
For equality in the binary initial segment count edges at their
larger endpoint, which has one earlier neighbour for each one-bit.
\end{proof}

For $N=2^r$ set $\Phi_N(k)=rk-2F(k)$, allowing $k>N$ in the
definition. This is the minimum boundary in $Q_r$ when $0\le k\le N$.
Complementing the last $k$ binary integers in the $r$-cube bitwise,
and then considering the first $k$ integers with a new leading one,
gives
\begin{equation}\label{eq:reflect}
 \Phi_N(N-k)=\Phi_N(k),\qquad
 \Phi_N(N+k)=\Phi_N(k)-2k\qquad (0\le k\le N).
\end{equation}
Also $\Phi_N(k)=k+\Phi_{N/2}(k)$ for $N\ge2$.

\begin{lemma}\label{lem:profile}
For integers $k\ge0$ the following bounds hold on the indicated ranges.
\begin{align}
 \Phi_N(k)&\ge k\quad(3k\le2N),\qquad
 \Phi_N(k)\ge 2k\quad(3k\le N),\qquad
 \Phi_N(k)\ge3k\quad(6k\le N),\label{eq:slopes}\\
 \Phi_N(k)&\ge N/2 &&\hspace{-25mm}(N/6\le k\le2N/3),\label{eq:plateau}\\
 \Phi_N(k)&\ge\min\{4k,N/4+k\} &&\hspace{-25mm}(0\le k\le N/4).\label{eq:small}
\end{align}
\end{lemma}
\begin{proof}
For the first two bounds proceed simultaneously by induction from
$N=1$. On $k\le N/2$, nonnegativity of $\Phi_{N/2}$ gives the first
bound. For $k\le N/3$ apply the first bound at size $N/2$ to get the
second at size $N$. For $N/2< k\le2N/3$ set $t=k-N/2\le N/6$.
Then $\Phi_N(k)=k+\Phi_{N/2}(t)-2t\ge k$ by induction.
A further recursion gives the third slope.

For~\eqref{eq:plateau}, on $[N/6,N/4]$ use
$k+\Phi_{N/2}(N/2-k)\ge N/2$. On the next three intervals with
endpoints $N/4,N/3,N/2,2N/3$ use $2k$, $N-k$ and $k$, respectively.
For~\eqref{eq:small} write $\Phi_N(k)=2k+\Phi_{N/4}(k)$.
Use the second slope at size $N/4$ up to $N/12$, then the first
slope at $N/4-k$ by reflection. When a smaller cube is unavailable
the conclusions follow by inspection for $N=1,2$.
\end{proof}

\section{Enlarging a half-size subcube}\label{sec:half}
Assume $m=2^d$ and $E(A)<m/2$. Theorem~\ref{thm:linear} supplies
a subcube $C$ with $D(A,C)<2m/3$. As $||C|-m|\le D(A,C)$ and the
two cardinalities are powers of two, only $m$ and $m/2$ are possible
for $|C|$. We treat the second case.

\begin{lemma}\label{lem:gain}
Let $|C|=N=m/2$ and $D(A,C)<2m/3$. If $E(A)<N$, some enlargement
of $C$ obtained by freeing one fixed coordinate contains more than
$3N/2$ vertices of $A$.
\end{lemma}
\begin{proof}
Write $N=2^r$ and $t=|C\setminus A|$. The outside part $A\setminus C$
has size $N+t$. The distance $N+2t<4N/3$ gives $6t<N$.
Suppose every such enlargement contains at most $3N/2$ vertices of $A$.
Call a disagreement with a fixed coordinate of $C$ a deviation.
We must account for both internal edges of the outside part and its
links to $C$. A vertex outside $C$ has at most one neighbour in $C$.

\paragraph{All deviation counts are at most $N/2$.}
Order the fixed coordinates arbitrarily and partition $A\setminus C$
by the location of the first deviation. Each part has size $b\le N/2$
and therefore at most $(r-1)b/2$ internal edges by
Lemma~\ref{lem:binary} and~\eqref{eq:slopes}. Charge an edge between
different parts to the endpoint whose first deviation is earlier,
placing $A\cap C$ last. Such an edge must correct the first deviating
bit, so each outside vertex receives at most one charge. Thus
\[
 2e(A)\le 2F(N-t)+(r+1)(N+t)
        =r(N-t)-\Phi_N(t)+(r+1)(N+t).
\]
It follows that $E(A)\ge N-t+\Phi_N(t)\ge N$, a contradiction.

\paragraph{Some deviation count $u$ exceeds $N/2$.}
Split the cube at that coordinate. The deviating face has $u$ vertices
of $A$ and the matching face contains $A\cap C$ and $v=N+t-u$
other vertices of $A$. Write $k$ for the number of links across the split.
We have
\begin{equation}\label{eq:links}
 k\le u,\qquad k\le v+N/2+t .
\end{equation}
Indeed, at most $v$ links land outside $C$ in the matching face.
All others use a deviating vertex of the enlargement, where at most
$3N/2-(N-t)$ such vertices are available. Within the matching face
there are at most $v$ edges between its two parts, hence
\[
 2e(A)\le 2F(N-t)+2F(v)+2v+2F(u)+2k .
\]
Substituting the profile shows that $E(A)\ge N$ will follow from
\begin{equation}\label{eq:target}
 2v+2k\le N+\Phi_N(t)+\Phi_N(u)+\Phi_N(v).
\end{equation}

Here $v<2N/3$ and $\Phi_N(t)\ge3t$. For $N/2<u\le N$ we have
$N-u=v-t$. By reflection and~\eqref{eq:plateau}--\eqref{eq:small},
\[
 \Phi_N(u)\ge\min\{4(v-t),\,N/4+v-t,\,N/2\}.
\]
If $u>N$, then $0<u-N\le t$ and~\eqref{eq:reflect}
gives $\Phi_N(u)=\Phi_N(u-N)-2(u-N)\ge0$.
We verify~\eqref{eq:target} over three ranges.
\begin{itemize}
\item For $v\le N/6$ we have $\Phi_N(v)\ge3v$ and $\Phi_N(u)\ge v-t$.
The right side of~\eqref{eq:target} is at least $N+4v+2t$, as required
by the second bound of~\eqref{eq:links}.
\item For $N/6\le v\le N/4$ use $\Phi_N(v)\ge N/2$ and
$\Phi_N(u)\ge4v-N/2-t$. Each term in the minimum dominates this
last expression by $3t\le N/2$ and $4v\le N$. The same lower bound
$N+4v+2t$ follows.
\item For $N/4\le v\le2N/3$ both $\Phi_N(v)\ge N/2$ and
$\Phi_N(u)\ge N/2-t$ hold. For the first term in the minimum use
$4v-3t\ge N/2$. Thus the right side is at least $2N+2t=2(v+u)$,
which suffices by $k\le u$.
\end{itemize}
This proves~\eqref{eq:target} and gives the remaining contradiction.
\end{proof}

\section{The equal-size estimate and attainment}
\begin{proof}[Proof of Theorem~\ref{thm:equal}]
If the first approximating subcube has size $m/2$, the enlargement
in Lemma~\ref{lem:gain} has size $m$ and distance less than $m/2$.
In either case we now have a cube $C$ of size $m$ at distance less
than $2m/3$. Write $q=|C\setminus A|=|A\setminus C|$, so $3q<m$.
The two parts of $A$ have at most $q$ links between them. Therefore
\begin{equation}\label{eq:cost}
 e(A)\le F(m-q)+F(q)+q,\qquad
 E(A)\ge 2\Phi_m(q)-2q\ge 2q=D(A,C).
\end{equation}
The last comparison uses the second bound in~\eqref{eq:slopes}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $j2^{-j}\le1/2$, we may assume $E(A)<m/2$ for the lower bound.
Choose $C$ as in the preceding proof. Applying the distance assumption
only to this $C$ gives
\[
 2^{-j}\le x=2q/m<1/2 .
\]
In particular the case $j=1$ is already impossible under the strict
excess assumption. As the initial segment of size $q$ spans $F(q)$
edges, Theorem~\ref{thm:linear} gives $2F(q)\le q\log q$. Thus
\[
 E(A)/m\ge x\log(1/x).
\]
This is the same-size estimate in the argument of
Ellis~\cite[Theorem 9 and Remark 3]{ellis}. The right side is concave
on $[2^{-j},1/2]$ and takes endpoint values $j2^{-j}$ and $1/2$,
giving the claimed lower bound.

For attainment take $d=j+1$ and $n=d+1$. Identify vertices with
subsets of $[n]=\{1,\ldots,n\}$. In the subcube $C=2^{[d]}$ replace
$[d]$ by $\{d+1\}$ to form $A$. This is a singleton exchange as in
Ellis~\cite[Remark 4]{ellis}. We lose $d$ edges and gain one, whence
$E(A)=2j$ and $D(A,C)=2=m/2^j$. A different subcube of the same
size meets $C$ in at most $m/2$ vertices, so its distance from $A$
is at least $m-2\ge2$. A different size alone forces distance at least
$m/2\ge2$. Thus all subcubes satisfy the required constraint.
\end{proof}

\begin{corollary}
For $1/4\le\delta\le1/2$ one has $f(\delta)=1/2$.
\end{corollary}
\begin{proof}
The feasible class shrinks as $\delta$ increases. Theorem~\ref{thm:main}
gives the same value at the two endpoints.
\end{proof}

\paragraph{An integer alternative.}
One can finish the lower bound directly from~\eqref{eq:cost}.
Assume $3q\le m$ and $2^{j+1}q\ge m$. Induct on $d$ to bound
$2\Phi_m(q)-2q$ from below by $jm/2^j$. There is no instance at
$m=1$. If $6q\ge m$, the two lower bounds $2q$ and $m/2$ on
$\Phi_m(q)$ add to at least $2q+m/2$. Otherwise $j\ge2$, and the
same $q$ satisfies the hypotheses at $(m/2,j-1)$. The increase of the
left side on doubling is $2q\ge m/2^j$, precisely the increment needed
in the inductive lower bound. This explains the integer comparison
in the formal proof. Neither argument determines $f$ throughout
$(1/2,1)$.

\section{Formal statements and finite checks}\label{sec:lean}
This paper develops the \src{stability/README.md}{subcube note} in
the author's \tree. The question arose in studying average sizes
of union-closed families. No closure assumption occurs in the results
here. We distinguish two quantifiers in the Lean development.
The lower bound in \sid{DyadicCube} and \sid{CubeBoundary} needs the
distance hypothesis only for cubes of the prescribed size.
The infimum and its witness in \sid{DyadicWitness} test all sizes.

The Lean vertices are subsets of a finite ground $V$. A subcube
fixes the coordinates off a free subset of $V$. Counting ordered
internal pairs gives $2e(A)$ and counting pairs from $A$ to its
complement gives $|\partial A|$. The normalized boundary in the
power-of-two case is $|\partial A|/|A|-(|V|-d)$. Taking finite
subsets of the natural numbers as grounds realizes every finite
dimension. In the namespace \texttt{Frankl.EdgeStability},
\texttt{dyadic\_minimum} asserts a least element and
\texttt{ellis\_eleven} identifies the infimum.
The unrestricted bound uses \sid{CubeStability} and
\texttt{sharp\_rate} supplies optimality. See the
\src{stability/verification.md}{statement audit} for the correspondence.

From the linked revision, with the pinned Lean toolchain, run
\begin{verbatim}
cd formal
lake exe cache get
lake build Frankl.DyadicWitness
\end{verbatim}
Two supplementary finite checks run from the repository root.
\begin{verbatim}
python3 -IBS stability/check.py
g++ -std=c++20 -O3 stability/cubes.cpp -o cubes
./cubes
\end{verbatim}
The \src{stability/check.txt}{Python transcript} covers all nonempty
families through dimension four, $2\,177\,939$ numerical instances
of the large-deviation case and the examples through $j=16$.
The \src{stability/cubes.txt}{C++ transcript} checks powers of two
through dimension five, translating a member to the origin. At $n=5$
and $m=16$ this leaves $300\,540\,195$ iterations.
These checks are separate from the proof for all dimensions.

\paragraph{AI disclosure.}
OpenAI Codex developed the arguments and generated most of the
exposition, formal proofs and computational checks for this project.
This preprint has not undergone independent human peer review.

\end{document}